\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A sharp transition for even subgraphs of cubic bipartite graphs},
 pdfauthor={Yiheng Fang}}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\K}{K_{3,3}}

\title{A sharp transition for even subgraphs\\of cubic bipartite graphs}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(P_G(t)\) count even edge sets of \(G\) with weight \(t\) per edge.
We maximize \(P_G(t)^{1/|V(G)|}\) over nonempty finite simple cubic
bipartite graphs without a \(K_{3,3}\) component for \(0<t\le1/3\).
The connected maximizer changes exactly once. Below the transition
it consists of two copies of \(K_{3,3}-e\) joined by two edges.
Above it the cube is optimal. At the transition both graphs maximize,
and every extremal graph is a disjoint union of maximizing components.
We evaluate chains of copies of \(K_{3,3}-e\) exactly and bound the
remaining cycle weights using the arrangement of squares through
each vertex. At \(t=1/3\) we obtain the sharp upper bound
\(450^{|V(G)|/8}\) on the number of red-blue edge colorings with
both colors at every vertex.
\end{abstract}

\section{Introduction}

An edge set \(F\) is \emph{even} if every vertex has even degree in
\((V(G),F)\). For a nonempty finite graph \(G\) of order \(n\), put
\[
 P_G(t)=\sum_{\substack{F\subseteq E(G)\\ F\text{ even}}}t^{|F|},
 \qquad \rho_G(t)=P_G(t)^{1/n}.
\]
Among finite simple cubic bipartite graphs, \(\K\) maximizes \(\rho_G(t)\)
for every \(0<t<1\). Which graphs maximize it when we exclude
\(\K\) as a component?

The coefficients of \(t^4\) and \(t^6\) in \(P_G\) count squares
(cycles of length four) and six-cycles, respectively. Consider the
cube \(Q\) and the graph \(D\) formed as follows. In two disjoint
copies of \(\K\), delete edges \(u_1v_1,u_2v_2\), one in each copy,
with both \(u_i\) on the left. Add \(u_1v_2,u_2v_1\).
The graph \(D\) has ten squares on twelve vertices, compared with
six on eight vertices for \(Q\). The cube has sixteen six-cycles
to just four in \(D\). We shall see that
\begin{equation}\label{examples}
\begin{aligned}
 P_Q(t)&=1+6t^4+16t^6+9t^8,\\
 P_D(t)&=(1+5t^4+2t^6)^2+(4t^4+4t^6)^2.
\end{aligned}
\end{equation}

\begin{theorem}\label{main}
Let \(G\) be a nonempty finite simple cubic bipartite graph with
no \(\K\) component. For every \(0<t\le1/3\),
\[
 \rho_G(t)\le M(t):=\max\{P_Q(t)^{1/8},P_D(t)^{1/12}\}.
\]
The two rates agree at a unique point \(t_*\) in this interval, with
\[
 0.22736773172<t_*<0.22736773173.
\]
Below \(t_*\) equality holds precisely for disjoint unions of copies
of \(D\), and above \(t_*\) precisely for disjoint unions of copies
of \(Q\). At \(t_*\) equality holds if and only if every component
is isomorphic to \(Q\) or \(D\).
\end{theorem}

\subsection{Ising partition functions and stability}

For \(t=\tanh\beta\) with \(\beta>0\), the zero-field Ising expansion
on a cubic graph is
\[
 \sum_{\sigma\in\{-1,1\}^{V(G)}}
 \exp\!\left(\beta\sum_{uv\in E(G)}\sigma_u\sigma_v\right)
 =2^n(\cosh\beta)^{3n/2}P_G(t).
\]
Indeed, expanding the edge factors \(\cosh\beta\,(1+t\sigma_u\sigma_v)\)
and summing over spins eliminates every term with an odd degree.
On a bipartite graph, reversing the spins on one side changes
\(\beta\) to \(-\beta\). The resulting weight of a monochromatic
edge relative to a bichromatic edge is \(\lambda=(1-t)/(1+t)\).

The partition function bounds of Galvin and Tetali~\cite{GT} and
Galvin~\cite{Galvin} give the unrestricted bipartite maximum at \(\K\).
Davies, Jenssen, Perkins and Roberts~\cite{DJPRenergy} proved the
antiferromagnetic Potts bound for all cubic graphs. Their stability
result~\cite[Proposition~23]{DJPRstability} gives a positive gap in
free energy per vertex at fixed \(0<\lambda<1\) when no component
is \(\K\). For a broader class of antiferromagnetic interactions,
Abdul-Hadi~\cite[Theorems~1.2 and~1.3]{AbdulHadi} determined the
optimal exponential rate of decay up to absolute constant factors.

Theorem~\ref{main} gives the exact rate for the bipartite two-spin
problem when \(1/2\le\lambda<1\). Indeed, if \(u\) vertices of a
simple cubic bipartite graph lie outside \(\K\) components, then
multiplication over components gives
\[
 P_G(t)\le P_{\K}(t)^{n/6}
 \left(\frac{M(t)}{P_{\K}(t)^{1/6}}\right)^u.
\]
The factor in parentheses is strictly less than one by stability,
and a maximizing component in Theorem~\ref{main} shows it is sharp.

\subsection{Edge colorings}

Naitik~\cite[Theorem~1]{Naitik} proved that a simple graph of order \(n\)
has at most \(102^{n/6}\) red-blue edge colorings without a
monochromatic \(K_{1,3}\), with equality precisely for unions of
copies of \(\K\). For cubic graphs this coloring condition requires
both colors at each vertex. The count of \(450\) for the cube
also appears in \cite[Lemma~10]{Naitik}.

\begin{corollary}
Under the hypotheses of Theorem~\ref{main}, at most \(450^{n/8}\)
red-blue edge colorings of \(G\) have both colors at every vertex.
Equality holds precisely for disjoint unions of cubes.
\end{corollary}

\begin{proof}
Give the edges independent uniform signs. For incident signs \(a,b,c\)
the indicator of seeing both colors is
\(\frac34(1-(ab+bc+ca)/3)\).
In the product over vertices, a term survives expectation exactly
when each edge is selected at both ends or neither. These terms
correspond bijectively to even sets \(F\), each a union of
vertex-disjoint cycles. They select one pair at each of \(|F|\)
vertices, and \(|F|\) is even by bipartiteness. Thus the count is
\[
 2^{3n/2}(3/4)^nP_G(1/3)=(3/\sqrt{2})^nP_G(1/3).
\]
Apply Theorem~\ref{main} and use \((3/\sqrt{2})^8P_Q(1/3)=450\).
\end{proof}

\section{Reducing chains of blocks}

Fix \(0<t\le1/3\). Since \(P_G\) factors over components, we first
take \(G\) connected under the hypotheses of Theorem~\ref{main}.
We evaluate chains of copies of \(\K-e\) exactly. After this reduction,
every remaining vertex lies on at most three ordinary squares, and
their arrangement will control the contribution of longer cycles.

A connected graph with \(m\) edges and \(n\) vertices has \(2^{m-n+1}\)
even sets. Choose any subset of the edges outside a rooted spanning
tree. Working upwards, each nonroot vertex forces the choice of its
parent edge by parity. The degree sum ensures even degree at the root.

The cube is \(K_{4,4}\) minus a perfect matching of antipodal pairs.
Each pair of left vertices determines one square, and each choice
of three vertices on each side supports one six-cycle. Indeed, the
two or three missing edges on those vertices complete uniquely to
a perfect matching in \(\K\), whose complement is the cycle.
In a subcubic graph every even set consists of vertex-disjoint cycles.
Thus of the \(32\) even sets in \(Q\), one is empty, six have size
four, sixteen have size six and the remaining nine have size eight.
This proves the first formula in \eqref{examples}.

Call a copy of \(\K-e\) a \emph{block}. Its two degree-two vertices
are its \emph{ports} and the other four its \emph{centers}. The ports
cannot be adjacent in \(G\), as this would complete a \(\K\) component.
Each has one external edge.

\begin{lemma}
Distinct blocks are vertex-disjoint.
\end{lemma}

\begin{proof}
Distinct vertices with identical neighborhoods are twins. No vertex has two
twins, since three such vertices would give a \(\K\) component.
The two centers on each side of a block are twins. A port has no
twin, since the only other vertices adjacent to both its neighboring
centers are the centers on its own side, which see the other port.

Thus a shared center is a center in both blocks. It determines its
twin and their common neighborhood, whose unique twin pair consists
of the opposite centers. Their neighborhood recovers the last port.
Hence the blocks coincide. At a shared port the two pairs of neighbors
serving as centers must intersect by cubicity, giving a shared center.
\end{proof}

In an even set, summing degrees over a block shows that its external
edges are both absent or both present. Put
\[
 A=1+5t^4+2t^6,\qquad B=4t^4+4t^6,\qquad r=B/A.
\]
With both absent the internal contribution is \(A\), since the block
has eight even sets and retains five of the nine squares of \(\K\).
With both present the ports have odd internal degree. Restoring the
missing edge identifies the internal choices with the \(16-8=8\)
even sets of \(\K\) containing it. Four are squares and four are
six-cycles, giving internal weight \(4t^3+4t^5=B/t\).

Contract each of the \(b\) blocks to a degree-two vertex. Let \(U\)
be the set of vertices outside blocks. If \(U=\varnothing\), the
contracted graph is a cycle of \(b\ge2\) vertices, allowing two
parallel edges. The joining edges all have the same state, so
\begin{equation}\label{ring}
 P_G(t)=A^b+B^b\le(A^2+B^2)^{b/2}.
\end{equation}
For \(b=2\) each left port must join the other block's right port,
giving \(D\) and the second formula in \eqref{examples}. For \(b>2\)
the inequality is strict, since dividing \(A,B\) by their Euclidean
norm puts both in \((0,1)\), where the \(b\)th power is smaller
than the square.

Suppose \(U\ne\varnothing\). Every contracted vertex lies on a
maximal chain between vertices of \(U\), since a cycle of contracted
vertices would be a whole component. A chain of \(k\ge1\) blocks
changes sides \(k+1\) times on joining edges and \(k\) times between
ports. Its ends are therefore in opposite classes. Replace it by
a \emph{weak edge} of weight \(tr^k\), retaining the edges of
\(J=G[U]\) as \emph{ordinary edges} of weight \(t\). This yields a
loopless cubic bipartite multigraph \(H\) with simple ordinary
subgraph \(J\).

Write \(P_H\) for the sum over even sets of the products of their
edge weights. The two chain contributions are \(A^k\) and
\(t^{k+1}(B/t)^k=tB^k\). The replacement preserves parity at both
ends, and an even set in \(H\) specifies all chain states, leaving
independent internal choices. Hence
\begin{equation}\label{reduce}
 P_G(t)=A^bP_H,\qquad n=6b+|U|.
\end{equation}
By construction \(J\) contains no block. A cube in \(J\) would be
a whole component of \(G\) by cubicity. We set aside \(G=Q\), so
\(J\) contains no cube either.

\section{Comparison with the cube}

Put \(x=t^2\) and \(y=9x\). We use natural logarithms.

\begin{proposition}\label{line}
For the reduced graph in \eqref{reduce}, with \(U\ne\varnothing\)
and \(G\ne Q\), we have
\[
 \frac{\log P_H}{|U|t^4}\le L(y):=\frac34+\frac{11}{60}y
 <\frac{\log P_Q(t)}{8t^4}.
\]
\end{proposition}

For the strict inequality write \(p(x)=6+16x+9x^2\), so
\(P_Q(t)=1+x^2p(x)\). Since \(\log(1+z)\ge z-z^2/2\) for \(z\ge0\),
\[
 \frac{\log P_Q(t)}{8t^4}\ge
 \frac{p(x)}8-\frac{x^2p(x)^2}{16}.
\]
The right side is concave, since every coefficient of degree at
least two is negative. Its values at \(0\) and \(1/9\) are
\(3/4=L(0)\) and \(98477/104976>14/15=L(1)\).
Its chord proves the strict inequality for \(0<y\le1\).

For each unoriented simple cycle \(C\) of \(H\), including pairs
of parallel edges, let \(w(C)\) be the product of its edge weights.
Dropping vertex-disjointness gives
\[
 P_H\le\prod_C(1+w(C)),\qquad \log P_H\le\sum_C w(C).
\]
For \(v\in U\) let \(c_j(v)\) count cycles of length \(j\) in \(J\)
through \(v\). Put
\[
 T_v=\sum_{\substack{j\ge4\\ j\text{ even}}}\frac{c_j(v)t^{j-4}}j,
 \qquad
 W_v=\frac1{2t^4}\sum_{\substack{e\ni v\\e\text{ weak}}}
                          \ \sum_{C\ni e}w(C).
\]
In \(t^4\sum_v(T_v+W_v)\) each ordinary cycle contributes its weight
once, and every other cycle contributes its weight once per weak edge.
It suffices to prove
\begin{equation}\label{local}
 T_v+W_v\le L(9x)\qquad(v\in U).
\end{equation}
Our bounds \(f(x)\) for \(T_v+W_v\) have nonnegative power series coefficients
and converge at \(1/9\). Since \(y^i\le y\) for \(i\ge1\),
\[
 f(x)\le(1-y)f(0)+yf(1/9).
\]
Thus we need only check \(f(0)\le3/4\) and \(f(1/9)\le14/15\).
Fix \(v\) and write \(d=\deg_J(v)\), \(s=c_4(v)\).

\subsection{Vertices incident with weak edges}

Suppose \(d<3\). Each weak edge has weight at most \(tr\), since
\[
 0<r\le4x^2(1+x)\le\frac{40}{81}x<\frac x2\le u:=\frac1{18}.
\]
For \(d=2\), the two ordinary neighbors of \(v\) have exactly \(s\)
common ordinary neighbors other than \(v\), so \(s\le2\).

\begin{lemma}\label{weak}
Let \(h=2u\) for \(d=0\), \(h=1+u\) for \(d=1\), and for \(d=2\)
let \(h=1\) if \(s<2\) and \(h=0\) if \(s=2\). Then
\[
 W_v\le R(x):=\frac{3-d}{4}
 \left[h+\bigl(d+(2-d)u\bigr)(1+2u)\frac{2x}{1-4x}\right].
\]
\end{lemma}

\begin{proof}
Deleting a fixed weak edge \(e=vw\) from a cycle leaves a simple
odd-length path from \(v\) to \(w\) avoiding \(e\). Paths of length
one have total weight at most \(th\). Of the two other edges at
\(v\), at most one ordinary edge can go to \(w\). If \(d=s=2\),
both ordinary neighbors have ordinary degree three, so neither
can be the endpoint \(w\) of a weak edge.

For odd length \(j\ge3\), the first step has total weight at most
\(t(d+(2-d)u)\). Each of the next \(j-2\) steps has at most two
choices of weight at most \(t\), and the last step to \(w\) has
total weight at most \(t(1+2u)\) by simplicity of \(J\). Use
\(\sum_{j\ge3,\ j\text{ odd}}(2t)^{j-2}t=2x/(1-4x)\).
Multiplying the path sum by \(tr\) for \(e\), summing over \(3-d\)
edges and dividing by \(2t^4\) gives the bound since \(r/(2x)\le1/4\).
\end{proof}

If \(d\le1\), then \(T_v=0\). For \(d=2\), order the ordinary
neighbors as \(a,b\). Each ordinary six-cycle through \(v\) has a
unique representation \(v,a,p,w,q,b,v\). There are at most \(4-s\)
ordered choices of distinct \(p,q\), and at most two common neighbors
\(w\) available outside \(\{a,b\}\). For \(s=2\) both \(p,q\) see
both \(a,b\), leaving at most one choice for \(w\).
Thus \(c_6(v)\le m_s\), where \((m_0,m_1,m_2)=(8,6,2)\).

For even \(j\ge8\), a directed cycle from \(v\) has at most
\(2\cdot2^{j-3}\) choices for its first \(j-2\) steps. The
penultimate vertex must be the other neighbor of \(v\).
Dividing by two for direction and using \(1/j\le1/8\) gives
\[
 T_v\le S(x):=\frac{s}{4}+\frac{m_s x}{6}+\frac{4x^2}{1-4x}
 \qquad(d=2).
\]
Set \(S=0\) for \(d\le1\). By Lemma~\ref{weak}, \(f=R+S\) bounds
\(T_v+W_v\), with endpoint values
\[
 \begin{array}{cc|c|ccc}
 d&s& f(0)&S(1/9)&R(1/9)&f(1/9)\\ \hline
 0&0&1/12 &0      &13/108 &13/108\\
 1&0&19/36&0      &247/324&247/324\\
 2&0&1/4  &32/135 &17/36  &383/540\\
 2&1&1/2  &9/20   &17/36  &83/90\\
 2&2&1/2  &169/270&2/9    &229/270
 \end{array}
\]
Every row satisfies both tests, proving \eqref{local} for \(d<3\).

\subsection{Ordinary degree three}

Now \(d=3\) and \(W_v=0\). Work in \(J\). Let \(N=\{a,b,c\}\)
be the neighborhood of \(v\), and \(Z\) the vertices at distance
two. For \(p\in Z\) set \(I_p=N_J(p)\cap N\) and \(i_p=|I_p|\).
Counting edges from \(N\) to \(Z\) and squares through \(v\) gives
\begin{equation}\label{layers}
 \sum_{p\in Z}i_p\le6,\qquad
 s=\sum_{p\in Z}\binom{i_p}{2}.
\end{equation}
If \(i_p=3\), then \(p\) is a twin of \(v\). Any other \(q\) with
\(i_q\ge2\) would give a block on \(\{v,p,q\}\cup N\), so \(s=3\).
Otherwise \(s\) counts the vertices with \(i_p=2\), at most three.

\begin{lemma}\label{six}
When \(d=3\), we have \(c_6(v)\le12\) for \(s\le1\) and
\(c_6(v)\le9\) for \(s=2\).
\end{lemma}

\begin{proof}
Here \(i_p\in\{1,2\}\). Write a six-cycle as \(v,a',p,w,q,b',v\),
with distinct \(a',b'\in N\) and distinct \(p,q\in Z\), fixing one
order of each pair \(\{p,q\}\) to avoid counting both directions.
If \(w\in N\), both \(I_p,I_q\) must have size two, intersecting
exactly in \(w\). This allows at most one cycle, only for \(s=2\).

For each common neighbor \(w\notin N\), the pair contributes
\(i_p i_q-|I_p\cap I_q|\) cycles, since \(a'\ne b'\).
For \(s\le1\), bound this by \((i_p^2+i_q^2)/2\) and sum over
pairs at each \(w\). At most three vertices of \(Z\) meet \(w\),
so each \(i_p^2\) has coefficient at most one there. Summing over
\(w\notin N\) gives at most
\[
 \sum_{p\in Z}(3-i_p)i_p^2=2\sum_{p\in Z}i_p\le12.
\]

For \(s=2\) there are two vertices of multiplicity two (doubles)
and at most two of multiplicity one (singles). Each double has
at most one neighbor outside \(N\). The pair of doubles contributes
at most three cycles with \(w\notin N\), since their two-element
sets meet. A double and a single contribute at most two, or at most
one if their sets meet. With at most one single this gives at most
\(3+4=7\) cycles with \(w\notin N\).

Suppose there are two singles. If they attach to the same member
of \(N\), their pair contributes zero. If the doubles share a
neighbor outside \(N\), it meets at most one single, giving at most
\(3+2+2=7\) cycles. Otherwise the four pairs consisting of a double
and a single contribute at most eight in total.

If the singles attach to different members of \(N\), they contribute
at most two cycles together, one per common neighbor outside \(N\).
Each double contributes at most three with the singles, since its set
contains at least one of their attachments. This gives \(2+3+3=8\)
unless the doubles share a neighbor outside \(N\). In that event
only one single can meet this neighbor. The two double sets are
distinct, as equal sets would force both singles to attach to the
third member of \(N\) by the degree bound. Thus the sets cover
\(N\), and the single meeting the shared neighbor, if present,
contributes at most three with the doubles together. Including both
the pair of doubles and the pair of singles gives at most \(3+3+2=8\).
Adding the possible cycle with \(w\in N\) proves the lemma.
\end{proof}

For even \(j\ge8\) there are at most \(3\cdot2^{j-3}\) choices
for the first \(j-2\) steps from \(v\) and at most two choices
for the penultimate vertex, excluding the initial neighbor.
Dividing by two gives \(c_j(v)\le3\cdot2^{j-3}\). This starts at
\(96\) and quadruples every two steps. For \(s\le2\), Lemma~\ref{six}
and the bound \(1/j\le1/8\) in the tail give
\[
 T_v\le\frac{s}{4}+\frac{mx}{6}+\frac{12x^2}{1-4x},
 \qquad m=\begin{cases}12&s\le1,\\9&s=2.\end{cases}
\]
At zero the bound is at most \(1/2\). At \(1/9\) it is at most
\(1/4+12/54+4/15<14/15\) for \(s\le1\) and equals
\(1/2+9/54+4/15=14/15\) for \(s=2\). This proves \eqref{local}
for these vertices.

\subsection{Three squares through a vertex}\label{three}

For \(s=3\) the squares contribute \(3/4\). The preceding estimate
for cycles of length at least eight gives \(4/15\) at \(x=1/9\),
already more than the remaining \(11/60\). Instead we use the cut
around the union of the three squares. In each case its vertex set
\(S\) has at most three edges to \(J-S\). A cycle through \(v\)
leaving \(S\) crosses this cut a positive even number of times,
hence exactly twice. For each unordered pair of cut edges, fix
their order. The rest of the cycle consists of a path through \(v\)
in \(J[S]\) and a path in \(J-S\), possibly of length zero.

\paragraph{No twin.}
By \eqref{layers}, \(Z\) consists of three doubles, and each
member of \(N\) occurs twice among their sets. Thus each pair
of \(N\) occurs once. Write the doubles as \(z_{ab},z_{ac},z_{bc}\)
according to their sets. For \(S=\{v\}\cup N\cup Z\), the graph
\(J[S]\) is a cube minus one vertex. Its cycles through \(v\)
are the three squares and three six-cycles. Indeed, the vertex
opposite \(v\) on a six-cycle is one of \(a,b,c\). Its two double
neighbors force the rest of the cycle. No longer cycle fits.

Only the doubles can have edges leaving \(S\), at most one each.
For a fixed pair of cut edges, relabel so the inside ends are
\(z_{ab},z_{ac}\). A path between them through \(v\) in \(J[S]\)
has even length at least four and at most six. For length four,
the neighbors immediately before and after \(v\) can be
\((a,c),(b,a)\) or \((b,c)\). For length six the path uses all
seven vertices. The order of \(v,z_{bc}\) forces the two possibilities
\[
 z_{ab}\,a\,v\,b\,z_{bc}\,c\,z_{ac},
 \qquad
 z_{ab}\,b\,z_{bc}\,c\,v\,a\,z_{ac}.
\]

If the outside ends coincide, simplicity forces the outside path
to have length zero. This adds three six-cycles and two eight-cycles.
At most one pair can have coincident ends, since three cut edges
ending at the same vertex would complete a cube in \(J\).
For distinct ends the outside path has even length \(j\ge2\).
There are at most \(2^{j-1}\) such paths, since each step before
the forced last step has at most two choices, including the first.
Each path gives three cycles of length \(j+6\) and two of length
\(j+8\). Allowing three pairs with distinct ends in addition to
the possible coincident pair only increases the bound. Thus
\begin{align*}
 T_v&\le \frac34+\frac{3x}{6}
       +\left(\frac{3x}{6}+\frac{2x^2}{8}\right)
       +\frac{3(3+2x)}8
        \sum_{\substack{j\ge2\\j\text{ even}}}2^{j-1}t^{j+2}\\
    &=\frac34+x+\frac{x^2}{4}
       +\frac{3(3+2x)}8\frac{2x^2}{1-4x}.
\end{align*}
Here we used \(1/8\) for the reciprocal lengths of all cycles
with distinct outside ends. The endpoint values are \(3/4\) and
\(1487/1620<14/15\), proving \eqref{local}.

\paragraph{A twin.}
Let \(p\) satisfy \(i_p=3\) and put \(S=\{v,p\}\cup N\).
Then \(J[S]=K_{2,3}\) has just three cycles through \(v\), all
squares. At most one edge leaves at each of \(a,b,c\). The outside
ends are distinct, since a repeated end would give another vertex
of \(Z\) of multiplicity at least two.

Fix cut edges \(aP,bR\), relabeling if necessary. The internal
paths from \(a\) to \(b\) through \(v\) are
\[
 a\,v\,b,\qquad a\,v\,c\,p\,b,\qquad a\,p\,c\,v\,b.
\]
These exhaust the possibilities since only \(v,p\) lie on their
side of the bipartition in \(S\). Thus each outside path from
\(P\) to \(R\) of even length \(j\ge2\) gives one cycle of length
\(j+4\) and two of length \(j+6\).

Let \(k\le2\) count the common neighbors of \(P,R\) in \(J-S\).
There are \(k\) paths of length two. For \(j\ge4\), the first
two steps have at most \(4-k\) choices. Indeed, \(P\) has at most
two outside neighbors, each allowing at most two further steps,
and at each common neighbor the step to \(R\) would arrive too
early. The next \(j-3\) steps have at most two choices each, and
the last step is forced. Bounding reciprocal cycle lengths by
\(1/8\) for \(j\ge4\), this pair contributes at most
\begin{align*}
 F_k(x)&=k\left(\frac{x}{6}+\frac{2x^2}{8}\right)
 +\frac{(4-k)(1+2x)}8
   \sum_{\substack{j\ge4\\j\text{ even}}}2^{j-3}t^j\\
 &=k\left(\frac{x}{6}+\frac{2x^2}{8}\right)
 +\frac{(8-2k)x^2(1+2x)}{8(1-4x)}
\end{align*}
to \(T_v\). We have \(F_k(0)=0\) and \(F_k(1/9)=(11+6k)/405\).
Adding the squares and at most three pair contributions gives
\(3/4\) at zero and at most
\[
 \frac34+3\cdot\frac{23}{405}=\frac{497}{540}<\frac{14}{15}
\]
at \(1/9\). This proves \eqref{local} in the last case.

\begin{proof}[Conclusion of the proof of Proposition~\ref{line}]
Summing the local bounds and applying the strict comparison with
the cube gives
\[
 \log P_H\le t^4\sum_{v\in U}(T_v+W_v)
 \le |U|t^4L(9x)<\frac{|U|}{8}\log P_Q(t).
\]
\end{proof}

\section{Equality and the crossover}

\begin{proof}[Proof of Theorem~\ref{main}]
First suppose \(G\) is connected. If \(U\ne\varnothing\) and \(G\ne Q\),
then \eqref{reduce} and Proposition~\ref{line} give
\[
 P_G(t)=A^bP_H<A^bP_Q(t)^{|U|/8}\le M(t)^{6b+|U|},
\]
since \(A\le P_D(t)^{1/2}\le M(t)^6\).
If \(U=\varnothing\), then \(n=6b\) and \eqref{ring} gives
\(P_G(t)\le P_D(t)^{b/2}\le M(t)^n\), with the first inequality
strict for \(b>2\). Thus only \(D\) and \(Q\) can be connected
maximizers.

Raising the two rates to the power \(24\) and using \eqref{examples}
gives \(P_D(t)^2-P_Q(t)^3=x^2g(x)\), where \(x=t^2\) and
\begin{align*}
 g(x)={}&2-40x+47x^2-392x^3-432x^4-1224x^5\\
        &{}-3326x^6-4856x^7-4026x^8-1808x^9-329x^{10}.
\end{align*}
On \([0,1/9]\), \(g'(x)\le-40+94/9<0\), while \(g(0)=2\) and
\(g(1/9)\le2-40/9+47/81<0\). Thus \(t_*\) is the square root of
the unique zero in this interval. For \(p_-=22736773172\),
\(p_+=22736773173\) and \(q=10^{11}\), rational substitution gives
\begin{align*}
 10^{-11}&<g((p_-/q)^2)<2\cdot10^{-11},\\
 -2\cdot10^{-10}&<g((p_+/q)^2)<-10^{-10}.
\end{align*}
These comparisons follow by clearing the denominator \(q^{20}\)
and give the stated enclosure.

For general \(G\), multiply the bounds over its components. All
factors are positive, so equality holds exactly when every
component attains \(M(t)\). The sign of \(g(t^2)\) allows only \(D\)
below \(t_*\), only \(Q\) above it, and either component at \(t_*\).
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}
\end{document}